\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdftitle={Single-clock reconstruction of local vacuum curvature with unknown initial velocities of freely falling relays},pdfauthor={Lin Tao}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\STF}{\operatorname{STF}}
\newcommand{\T}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\title{Single-clock reconstruction of local vacuum curvature\\with unknown initial velocities of freely falling relays}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
Can one clock distinguish local curvature from the unknown motion of freely falling relays? We prescribe five initial Fermi positions at scale h in a smooth vacuum spacetime. Each relay has an independent unknown initial coordinate velocity bounded by a constant times h squared. On the same trajectories, ten radial echoes at two launch times, seven pairs of opposite triangular returns and one additional directed return determine all ten curvature components and fifteen scaled velocity coordinates at cubic order. We derive the timing map from first-arriving null geodesics with moving endpoints. The even data constrain the velocities up to a common infinitesimal rotation. The odd data separate this rotation from magnetic curvature. The first 24 readings leave a one-dimensional algebraic ambiguity. An exact vacuum plane-wave comparison shows that echoes and reverse differences alone can agree through cubic order for distinct magnetic blocks. The inverse has error of order h for exact times and remains valid for nearby known unit directions. It requires trusted initial positions and ideal forwarding.
\end{abstract}

\section{Introduction}
The electric and magnetic blocks of curvature relative to a timelike observer encode local tidal and mixed time--space curvature. Gravitational compasses based on relative acceleration or clock comparisons already supply explicit curvature reconstruction schemes \cite{compass,clock,extended}. Fermi normal coordinates give the standard local metric expansion \cite{fermi}. Radar ranging uses one clock and a reflected light signal \cite{perlick}; Sagnac analyses yield a magnetic curvature contribution to the counter-propagating travel-time difference \cite{frau,fraugw}. These established facts do not by themselves give a joint inverse for independently drifting, freely falling relays whose initial velocities are unknown and whose interaction events differ between forward and reverse routes.

The question here is whether the unknown initial velocities can be removed using the timing record itself. They are small, but their effect on a light trip of length $O(h)$ is of order $h^3$, exactly the curvature order of interest. Subtracting opposite return times alone cannot in general eliminate this ambiguity. We instead keep both raw directed times. Their sum, together with radial echoes, restricts the allowed initial motion to a common infinitesimal rotation. Their difference then separates this residual rotation from magnetic curvature for a concrete five-relay geometry. A second epoch of radial echoes determines the electric block without supplying it from an independently calibrated compass.

The result concerns a fixed local smooth geometry and a finite family of scaled preparations. The observer's frame, initial positions and scale are trusted geometric inputs. The only recorded quantities after preparation are elapsed times of the central clock. No distant timestamps, clock rates, velocity readouts, optical phase comparisons or forced stationary relay trajectories are used. The leading coefficient is determined in the limit $h\to0$, not exactly at a single finite scale with arbitrary higher metric derivatives.

\section{Geometry and a fixed timing schedule}
Set the speed of light to one, use signature $(-+++)$, and adopt
\begin{equation*}
 R^\rho{}_{\sigma\mu\nu}=\partial_\mu\Gamma^\rho_{\nu\sigma}-\partial_\nu\Gamma^\rho_{\mu\sigma}
 +\Gamma^\rho_{\mu\lambda}\Gamma^\lambda_{\nu\sigma}-\Gamma^\rho_{\nu\lambda}\Gamma^\lambda_{\mu\sigma}.
\end{equation*}
Let $\gamma(t)$ be a timelike geodesic parametrized by proper time, with $p=\gamma(0)$, and $e_\mu(t)$ a parallel orthonormal tetrad, $e_0=\dot\gamma$, oriented by $\eps_{123}=1$. Fermi coordinates are $(t,x)\mapsto\exp_{\gamma(t)}(x^ie_i(t))$. At $p$ define
\begin{equation}
 E_{ij}=R_{0i0j},\qquad B_{ij}=\tfrac12\eps_i{}^{kl}R_{kl0j}.
 \label{EB}
\end{equation}
Assume a smooth vacuum neighborhood. By the Ricci and Bianchi identities, $E,B\in\STF(3)$ (real symmetric trace-free matrices). In particular the spatial block is fixed by
\begin{equation}
 R_{ikjl}=-\eps_{ikm}\eps_{jln}E_{mn}.
 \label{spatial}
\end{equation}
Indeed, writing it as $\eps_{ikm}\eps_{jln}S_{mn}$ with $S=S^T$, the vacuum contraction gives $\operatorname{tr}(S)I-S=E$. Tracing gives $\operatorname{tr}S=0$, so $S=-E$. The trace of $B$ vanishes by the algebraic Bianchi identity and its antisymmetric part by $R_{0i}=0$.

At $t=0$ place five relays at $x=ha_i$, where
\begin{equation}
 \begin{split}
 a_1&=(1,0,0),\quad a_2=(0,1,0),\quad a_3=(3,4,0)/5,\\
 a_4&=(3,0,4)/5,\quad a_5=(0,3,4)/5.
 \end{split}\label{positions}
\end{equation}
They are subsequently geodesic, with actual initial coordinate velocities
\begin{equation}
 \dot x_i(0)=h^2 V_i(h),\qquad \sup_{h,i}|V_i(h)|<\infty .\label{vel}
\end{equation}
No convergence of $V_i(h)$ is required. Each bounded choice yields future unit timelike initial data for sufficiently small $h$, by normalizing $(1,h^2 V_i)$ in the metric at the prepared event. In a given preparation at scale $h$, all readings refer to these same worldlines; none is restarted at a later launch.

For clarity, work in a convex normal radar neighborhood and take first arrivals within that local domain. If first arrival is meant globally, require a causally convex laboratory neighborhood contained in the normal chart. Local data cannot exclude distant causal shortcuts otherwise. Each route is tagged, forwarded from its true first receipt event with zero delay and sufficient angular coverage to reach the designated next receiver. Ideal test signals and relays have negligible recoil and mutual interference. No prescribed ray tangent or specular reflection law is needed. Multiple routes may be emitted simultaneously; the model assumes distinct tags and independent forwarding. Earlier arrivals along a different route are not readings of the specified completed route.

\begin{table}[ht]
\centering
\caption{Fixed schedule on the same five released relays. The launch time is central proper time. Each route contributes its own central elapsed time.}
\label{schedule}
\begin{tabular}{@{}p{0.56\linewidth}cc@{}}
\toprule
Route(s) & Launch & Count\\\midrule
$0\to i\to0$, all $i=1,\ldots,5$ & $0,h$ & 10\\
Both $0\to i\to j\to0$ and $0\to j\to i\to0$, pairs $12,13,14,15,24,25,34$ & $0$ & 14\\
$0\to2\to3\to0$ & $0$ & 1\\\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{main}
Under the assumptions above, the schedule in Table~\ref{schedule} admits a fixed linear inverse of its normalized cubic timing data for $(E,B,V_1,\ldots,V_5)$, with component errors $O(h)$ from true timings. Its coefficient map has rank 25. The errors are uniform for the fixed smooth metric over any fixed bounded set of scaled initial velocities. With a further reverse return $0\to3\to2\to0$ there are 26 raw timings but still 25 independent cubic scalars. If two admissible fixed geometries and bounded velocity families give joint timings differing by $o(h^3)$, their $E$ and $B$ at the central event agree.
\end{theorem}
The next sections derive the data model, the inverse and the rank certificate. Throughout, normalized time means the elapsed time less its known flat limiting length times $h$, divided by $h^3$. The scale and Fermi locations are not inferred from those same times.

\section{Moving endpoints and true null first arrivals}
In the bounded scaled region $|t|+|x|=O(h)$ the Fermi expansion \cite{fermi} is
\begin{align}
 g_{00}&=-1-E_{ij}x^ix^j+O(h^3),\\
 g_{0i}&=G_i(x)+O(h^3),\qquad G(x)=-\tfrac23 x\times(Bx),\\
 g_{ij}&=\delta_{ij}-\tfrac13R_{ikjl}x^kx^l+O(h^3). \label{fermi}
\end{align}
For a direct check, vary the radial exponential along the central
worldline or in the initial spatial tangent. Write $X=x^ie_i$ and
$\mathcal R_XY=R(Y,X)X$ with $R(Y,X)=[\nabla_Y,\nabla_X]-\nabla_{[Y,X]}$.
After parallel transport back to the base, the coordinate vectors at
affine parameter one are $e_0-\mathcal R_X e_0/2+O(|x|^3)$ and
$e_i-\mathcal R_X e_i/6+O(|x|^3)$, respectively. Indeed the Jacobi
equation integrates twice with initial pairs $(e_0,0)$ and $(0,e_i)$,
so the weights are $\int_0^1(1-u)\,du$ and $\int_0^1u(1-u)\,du$.
Taking inner products yields the three quadratic terms above.

Here $R_{0jik}=R_{ik0j}=\eps_{ikm}B_{mj}$, which fixes the sign of $G$ in our convention. The coefficients are evaluated at $p$; replacing their central-time dependence by the value at $p$ adds $O(h^3)$ to the metric. The spatial derivative error is $O(h^2)$ and time derivatives of $g-\eta$ are $O(h^2)$. These are smooth Taylor bounds, not an assumption of stationarity. After rescaling $(t,x)=h(T,X)$ and dividing the pullback metric by $h^2$, the metric is $\eta+O(h^2)$ in $C^2$ on bounded scaled sets.

The coordinate-time geodesic equation, with $W=(1,\dot x)$, reads
\begin{equation*}
 \ddot x^i=-\Gamma^i_{\mu\nu}W^\mu W^\nu+\dot x^i\Gamma^0_{\mu\nu}W^\mu W^\nu .
\end{equation*}
Initially $\dot x=O(h^2)$. On any fixed bounded time interval $0\le t\le C_0h$, a bootstrap using $\Gamma=O(h)$ gives $\dot x_i=O(h^2)$ and $x_i-ha_i=O(h^3)$: first bound $|\dot x_i|\le1,|x_i|\le2h$ and integrate the $O(h)$ acceleration, obtaining strictly improved bounds. Since $\Gamma^i_{00}=E^i{}_j x^j+O(h^2)$, all velocity-dependent terms are higher order, and $\ddot x_i=-h E a_i+O(h^2)$. Hence the actual trajectories satisfy
\begin{equation}
 x_i(hT)=h a_i+h^3 U_i(T)+O(h^4),\qquad
 U_i(T)=T V_i(h)-\tfrac12 T^2 E a_i .\label{traj}
\end{equation}
The centre has $a_0=0,U_0=0$. Both initial drift and tidal acceleration enter the cubic order. The expansion and bounded $T$ derivative of $U_i$ hold uniformly over bounded $V_i(h)$, including nonsmooth dependence on $h$.

\begin{lemma}[One true null leg]\label{leglemma}
Let a leg run from template vertex $w$ to $z$, $w\ne z$, with $L=|z-w|$ and $d=(z-w)/L$. Let $S,S+L$ be the flat scaled departure and arrival times obtained from the launch and preceding route lengths. Denote by $H^{(2)}$ the quadratic polynomial part of $g-\eta$ in \eqref{fermi}, with argument $X$ in scaled units. Then the actual first-arrival interval is
\begin{align}
 \Delta t&=hL+h^3\{d\cdot[U_z(S+L)-U_w(S)]+M(w,z)\}+O(h^4),\label{leg}\\
 M(w,z)&=\tfrac12\int_0^L\big[H^{(2)}_{00}(X)+2G(X)\cdot d+H^{(2)}_{ij}(X)d^id^j\big]d\lambda,\quad X=w+\lambda d.\label{M}
\end{align}
All errors are uniform for the fixed finite routes and bounded initial velocities.
\end{lemma}
\begin{proof}
The scaled affine geodesic endpoint map is a perturbation of the flat map, whose initial-tangent derivative on affine parameter $[0,1]$ is the identity. Uniform inverse-function estimates for endpoints in compact neighborhoods of the nondegenerate limiting pairs give a unique nearby geodesic. In original coordinates it has the form $q(s)=q_s+sD+\zeta(s)$, with $D=q_t-q_s$, $\zeta(0)=\zeta(1)=0$ and $\|\zeta\|_{C^1}=O(h^3)$; the scaled Christoffel symbols are $O(h^2)$. The integrated affine metric energy for these endpoints is
\begin{equation}
 \eta(D,D)+\int_0^1 H^{(2)}(x_s+s(x_t-x_s))(D,D)\,ds+O(h^5).\label{energy}
\end{equation}
The flat first variation is exactly zero, $2\int_0^1\eta(D,\dot\zeta)ds=0$. The flat quadratic bending term and the substitution of the chord for the actual path only in the quadratic metric term cost $O(h^6)$; here $D=O(h)$, $\zeta,\dot\zeta=O(h^3)$, $H^{(2)}=O(h^2)$ and its derivative is $O(h)$. The Taylor remainder costs $O(h^5)$. Thus setting \eqref{energy} to zero is the true null condition to the displayed order, not a constraint that the ray follow its chord.

For a fixed departure event, the rescaled energy as a function of receiver time has flat expression $L^2-(T_t-T_s)^2$, whose future root is simple with derivative $-2L$. The moving endpoint has scaled positional and time derivative perturbations $O(h^2)$ by \eqref{traj}. A uniform simple-root estimate gives a unique nearby future root, displaced by $O(h^2)$ in scaled time. It needs no differentiability of the family $V_i(h)$ in $h$. Induct along the finite routes from the actual previous receipt event, so the departure and arrival times differ from their flat values by $O(h^3)$ in unscaled units. The geodesic is future-directed by continuity. In a convex normal causal domain this null connection is on the local causal boundary. An earlier causal arrival on the same timelike receiver would make the found null endpoint chronologically reachable by concatenation with a timelike segment, a contradiction. This proves the required first-arrival interpretation leg by leg.

Substitute \eqref{traj} in the flat part of \eqref{energy}. Replacing the scaled interaction times in $U$ by the flat times costs $O(h^5)$ in position, using their $O(h^2)$ differences and the uniform derivative bound. The perturbation integral may use the leading endpoint positions and tangent with error $O(h^6)$ in energy. Dividing by $2hL$ gives \eqref{leg}--\eqref{M} with error $O(h^4)$. Adding successive leg durations is exactly the centre's elapsed proper time. In particular the reversed route need not visit either relay at the same event as the forward route.
\end{proof}

\section{Electric block from two launch epochs}
For a radial echo at launch $t=sh$ define $Q_i(s)=(\T_{0i0}(s)-2h)/h^3$, $r_i=a_i\cdot V_i$, and $e_i=a_i^TEa_i$. At the leading bounce time $T=s+1$, the radial displacement is counted twice. The magnetic and spatial metric terms vanish along radial chords by antisymmetry; each metric correction is $-e_i/6$. Equations \eqref{traj}--\eqref{M} give
\begin{equation}
 Q_i(s)=2(s+1)r_i-\big[(s+1)^2+1/3\big]e_i+O(h).\label{echo}
\end{equation}
In particular, $r_i=0,s=0$ recovers the calibrated echo coefficient $-4e_i/3$, which includes the relay motion, not just the optical correction $-e_i/3$. Taking two launch times on the same worldline, $s=0,c>0$, gives
\begin{align}
 e_i&=\frac{(1+c)Q_i(0)-Q_i(c)}{c(c+2/3)}+O(h),\\
 r_i&=\tfrac12[Q_i(0)+4e_i/3]+O(h).\label{recovere}
\end{align}
Use $c=1$ in Table~\ref{schedule}. This eliminates the actual unknown radial velocities at each $h$, not between different preparations. In the STF coordinate order $(E_{11},E_{22},E_{12},E_{13},E_{23})$ the five projections have matrix
\begin{equation}
 L_E=\begin{pmatrix}
 1&0&0&0&0\\0&1&0&0&0\\9/25&16/25&24/25&0&0\\-7/25&-16/25&0&24/25&0\\-16/25&-7/25&0&0&24/25
 \end{pmatrix},\qquad \det L_E=\frac{13824}{15625}.\label{LE}
\end{equation}
Hence the electric block is determined by the ten echoes, along with the five $r_i$. No magnetic calibration or external electric data is used.

\section{Even and odd data of triangular routes}
For an ordered pair $a=a_i,b=a_j$ of distinct unit vectors, let $\ell=|b-a|$, $d=(b-a)/\ell$, $C=a\times b$. Launch at $sh$. The two relay receipt times in the flat limiting forward route are $s+1$ at $a$ and $s+1+\ell$ at $b$; these are interchanged in the reverse route. The actual times have $O(h^2)$ scaled corrections, already controlled in Lemma~\ref{leglemma}. Let $F_\pm=(\T_\pm-h(2+\ell))/h^3$ denote the normalized times. Define the even metric correction, identical for reversed chords,
\begin{equation*}
 M_e(E)=\tfrac12\sum_{w\to z\in(0,a,b,0)}\int_0^{|z-w|}(H^{(2)}_{00}(X)+H^{(2)}_{ij}(X)d^id^j)d\lambda .
\end{equation*}
Here the direction $d$ inside each integral is the direction of that leg. By \eqref{spatial}, this known functional after \eqref{recovere} depends only on $E$. A fully explicit expression for its leg integral, with $L=|z-w|$ and $d=(z-w)/L$, is
\begin{equation*}
 -\frac{L}{6}(w^TEw+w^TEz+z^TEz)+\frac{L}{6}(d\times w)^TE(d\times w).
\end{equation*}
The second term is constant along the chord and follows from the vacuum spatial block. We subtract this even correction \emph{and} the electric endpoint terms:
\begin{align}
 P_+(s;E)&=M_e(E)-\tfrac12\big[(s+1)^2(a-d)\cdot Ea+(s+1+\ell)^2(b+d)\cdot Eb\big],\\
 P_-(s;E)&=M_e(E)-\tfrac12\big[(s+1+\ell)^2(a-d)\cdot Ea+(s+1)^2(b+d)\cdot Eb\big].\label{P}
\end{align}
Their difference is $K(1+1/\ell)(a^TEa-b^TEb)$, where $K=\ell(s+1)+\ell^2/2$; electric effects do not in general disappear merely by reversal.

The forward magnetic metric contribution is only on the middle chord: $X\cdot G(X)=0$ on a radial leg. Using $(b-a)\times X=-C$ gives
\begin{equation}
 m=\int_a^b G(X)\cdot dX=\tfrac13 C\cdot B(a+b).\label{mag}
\end{equation}
The reverse contribution is $-m$. This agrees, after matching orientation and signs, with the established fixed-loop curvature flux \cite{frau,fraugw}; here it is only the propagation part of the moving-endpoint expansion. Write $A=(a-d)\cdot V_i$, $D=(b+d)\cdot V_j$ and $Z_\pm=F_\pm-P_\pm$. Summing \eqref{leg} yields
\begin{align}
 Z_+(s)&=(s+1)A+(s+1+\ell)D+m+O(h),\\
 Z_-(s)&=(s+1+\ell)A+(s+1)D-m+O(h).\label{Z}
\end{align}
The two terms from each relay come from its incoming and outgoing leg, with the same interaction event on that route. Across routes the times differ by $\ell h+O(h^3)$.

In the exact coefficient model (suppressing $O(h)$), sum and difference give
\begin{align}
 L_{ij}&=\frac{Z_++Z_-}{2(s+1)+\ell}=A+D,\\
 S_{ij}&=a\cdot V_j+b\cdot V_i=(\ell+1)(r_i+r_j)-\ell L_{ij},\label{sym}\\
 J_{ij}&=Z_+-Z_--(\ell+1)(r_j-r_i)\nonumber\\
 &=b\cdot V_i-a\cdot V_j+\tfrac23 C\cdot B(a+b).\label{odd}
\end{align}
The radial sign follows from $\ell(D-A)=(\ell+1)(r_j-r_i)+b\cdot V_i-a\cdot V_j$. The odd velocity term in \eqref{odd} is independent of launch offset. By contrast the even raw timings encode symmetric relative motion.

\paragraph{Calibrated initialization as a check.}
If the centre's rest vector is parallel transported along the initial radial spacelike geodesic to $ha$, the leading coordinate velocity is $h^2(a\times Ba)/2+O(h^3)$. To see this, at $x=ra$, $\Gamma^i_{j0}=(\partial_jG_i-\partial_iG_j)/2+O(r^2)$. Homogeneity and $x\cdot G=0$ yield $x^j\Gamma^i_{j0}=3G_i/2+O(r^3)$; integrating the transport equation gives the stated coefficient, with time component $1+O(h^2)$. The radial projection is exactly zero by the radial Gauss lemma and preservation of orthogonality to the radial geodesic. Thus if actual velocity equals the transported one, \eqref{odd} gives $C\cdot B(a+b)/6$. For orthogonal $a,b$ at $s=0$, the complete difference is
\begin{equation*}
 (\T_+-\T_-)/h^3=(2+3/\sqrt{2})(a^TEa-b^TEb)+C\cdot B(a+b)/6+O(h).
\end{equation*}
In this calibration, the magnetic coefficient is one quarter of the fixed-chord propagation coefficient, due to the actual transverse drift. In the inverse below no such relation is imposed. If $\dot x_i(0)=v_i^{\rm PT}(h)+h^2u_i(h)$ with arbitrary bounded errors, \eqref{vel} holds and recovered $u_i=V_i-a_i\times Ba_i/2+O(h)$; this is an output conversion, not an input to the reconstruction.

\section{Finite inverse and rank certificate}
\subsection{Symmetric constraints determine motion modulo rotation}
Use all five radial projections and the seven $S_{ij}$ from the pair set
\begin{equation*}
 \mathcal P=(12,13,14,15,24,25,34).
\end{equation*}
These twelve constraints on fifteen velocity coordinates have exactly the kernel $V_i=\Omega\times a_i$ for a common $\Omega\in\R^3$. In fact $a_1,a_2,a_4$ form a basis. In the homogeneous system the linear map $K_0a_i=V_i$ on this basis is skew because its symmetric bilinear form vanishes on the three diagonal pairs and on $12,14,24$. Subtract its common skew field from every velocity. Then the residual at relays $1,2,4$ vanishes. The residual at $3$ has zero projection onto $a_3,a_1,a_4$ by the radial constraint and edges $13,34$; these are independent. Similarly the residual at $5$ has zero projection onto $a_5,a_1,a_2$ by the radial constraint and edges $15,25$. Thus all residuals vanish. Conversely a common skew field satisfies every constraint. The rank is exactly 12.

Choose a fixed linear section of this surjective system, for instance the minimum Euclidean norm solution $V^0$. Every compatible velocity is
\begin{equation}
 V_i=V_i^0+\Omega\times a_i.\label{rot}
\end{equation}
The remaining rotation is an actual initial motion of the relays, not a choice of a rotating Fermi frame. With perturbed normalized data, surjectivity makes the same fixed section applicable, with an $O(h)$ discrepancy in \eqref{rot}.

\subsection{The last directed reading and the magnetic inverse}
The pair $23$ is not in $\mathcal P$, but its symmetric quantity $L_{23}$ can already be computed from $V^0$ by \eqref{sym}, since a common skew field leaves $r_i,S_{ij}$ invariant for every pair. One extra forward return $0\to2\to3\to0$ at $s=0$ determines its odd quantity through
\begin{equation}
 Z_+-Z_-=2Z_+-(2+\ell)L_{23}+O(h).\label{extra}
\end{equation}
The left side equals the difference that the two true raw returns would give to the stated order. This is not a distant readout of the unrecorded reverse path. If the apparatus requires bidirectional emission, record both actual times; the second is redundant only in the cubic coefficient model, and provides a consistency check at finite scale.

For the ordered eight pairs $\mathcal K=(12,13,14,15,24,25,34,23)$, define $C_{ij}=a_i\times a_j$ and subtract the velocity section from \eqref{odd}:
\begin{equation}
 Y_{ij}=J_{ij}-(a_j\cdot V_i^0-a_i\cdot V_j^0)
 =2C_{ij}\cdot\Omega+\tfrac23 C_{ij}\cdot B(a_i+a_j).\label{Y}
\end{equation}
In coordinates $(\Omega_1,\Omega_2,\Omega_3,B_{11},B_{22},B_{12},B_{13},B_{23})$ with $B_{33}=-B_{11}-B_{22}$ the matrix is
\begin{equation}
 \mathsf D=\begin{pmatrix}
 0&0&2&0&0&0&2/3&2/3\\
 0&0&8/5&0&0&0&64/75&32/75\\
 0&-8/5&0&0&0&-64/75&0&-32/75\\
 0&-8/5&6/5&-8/25&-16/25&-8/15&2/5&-14/75\\
 8/5&0&-6/5&16/25&8/25&8/15&14/75&-2/5\\
 8/5&0&0&0&0&64/75&32/75&0\\
 32/25&-24/25&-24/25&96/125&0&-16/375&-16/375&-64/125\\
 0&0&-6/5&0&0&0&-6/25&-18/25
 \end{pmatrix}.\label{matrix}
\end{equation}
Its determinant is $\det\mathsf D=4194304/732421875\ne0$ (an exact-arithmetic reproduction is given in the Appendix). The inverse is now explicit: compute $E,r_i$ from the echoes, form $S_{ij},J_{ij}$ from the paired readings, solve the symmetric system for $V^0$, use \eqref{extra} for the last pair, then solve \eqref{Y} and add the rotation in \eqref{rot}. Every length and inverse matrix is a fixed constant. Restoring the $O(h)$ remainders in the normalized data therefore yields $O(h)$ reconstruction errors. This proves Theorem~\ref{main}. In particular different fixed curvature jets cannot give data differing by $o(h^3)$ even with arbitrary bounded, scale-dependent velocity errors.

\subsection{Counts and a scoped rank deficiency}
The first 24 readings in Table~\ref{schedule} give ten electric and radial constraints, seven symmetric velocity constraints and seven odd constraints. The rank of the first seven rows of $\mathsf D$ is 7; their three-column rotation block has rank 3. A kernel vector is
\begin{equation}
 (44/45,4/5,-4/9,-11/18,-17/18,-2,1/3,1)^T,\label{kernel}
\end{equation}
whose last five entries are nonzero and whose response to the eighth row is $-4/15$. Hence the specific 24-scalar base coefficient system is deficient by exactly one dimension and does not separate the magnetic block in the algebraic model. One extra directed return is necessary and sufficient to complete that base inverse. This is an algebraic rank statement, not a claim that \eqref{kernel} is a separately exhibited exact vacuum jet. The legal vacuum negative control is given below.

The full 25-scalar count equals the dimension of the joint linear coefficient model (five electric, five magnetic and fifteen velocity coordinates); it is not a universal minimum for determining only curvature or for a different constellation. If $E$ is independently known, only one echo per relay is needed for this inverse and the count becomes 20. With the 26-return bidirectional schedule, the omitted raw return is only redundant at cubic order, not necessarily in its higher-order terms or noise. A delayed repeat of a previously paired triangle does not produce a new cubic row once $E$ is known: by \eqref{Z}, $Z_\pm(c)-Z_\pm(0)=cL_{ij}$. Delay is useful for the echo separation, not a universal cure for transverse drift.

\subsection{Stability under known changes of direction}
Write $A(q)$ for the 25 raw cubic rows at a labelled tuple $q$ of
distinct unit directions. Lemma~\ref{leglemma} makes its entries real
analytic there, since each leg length is positive. At \eqref{positions}
its determinant is nonzero. Hence on a sufficiently small closed
neighborhood the least singular value has a positive lower bound
$\sigma$. The same schedule with the inverse recomputed at the known
directions gives, for Euclidean raw time error at most $\delta$,
\[
 \|\widehat\theta-\theta\|_2\le \sigma^{-1}(C h+\delta/h^3),
 \qquad \theta=(E,B,V_1,\ldots,V_5)
\]
in the stated independent coordinates. The remainder is uniform by
compactness and the positive minimum leg length. Moreover the invertible
tuples form an open dense set. The ordered configuration space is
connected, since points can move one at a time via distinct auxiliary
positions avoiding finitely many occupied points on the sphere. The
analytic determinant therefore cannot vanish on an open subset.
There is no uniform conditioning claim on this entire set.

\section{A vacuum ambiguity of echoes and reverse differences}
\begin{proposition}\label{negative}
For a unit-radius template constellation, data consisting solely of radial echoes and opposite-direction triangular differences at finitely many bounded nonnegative launch offsets need not identify $B$ through cubic order, even among smooth vacuum geometries and bounded $O(h^2)$ initial velocities. This failure can occur with the electric block identical in the two geometries.
\end{proposition}
\begin{proof}
For arbitrary $B$ choose the actual scaled velocities $V_i=\tfrac23 a_i\times Ba_i$. Their radial projections vanish. For every pair,
\begin{equation*}
 b\cdot V_i-a\cdot V_j=-\tfrac23(a\times b)\cdot B(a+b).
\end{equation*}
Hence the magnetic contribution in \eqref{odd} cancels identically, and the echoes in \eqref{echo} depend only on $E$. The electric difference in \eqref{P} also depends only on $E$. This cancellation holds at both launch epochs and any fixed bounded nonnegative launch offsets, using the same actual worldlines within each preparation.

For a genuine vacuum realization take the exact Brinkmann plane wave
\begin{equation*}
 ds^2=-2\,du\,dv+dx^2+dy^2+k(x^2-y^2)du^2,\qquad k\ne0.
\end{equation*}
Its transverse curvature components $R_{uxux}=-k$, $R_{uyuy}=k$ have zero trace, so the metric is Ricci flat. At $x=y=0$ set $t=(v+u)/\sqrt2$, $z=(v-u)/\sqrt2$. The $t$-axis is geodesic; the coordinate axes along it provide a parallel orthonormal tetrad. In the oriented spatial frame $(x,y,z)$ at $p$, $E=\operatorname{diag}(-k/2,k/2,0)$ and $B_{12}=B_{21}=k/2$ with other entries zero. In particular $R_{zx0x}=k/2\ne0$. Compare with the pullback metric under the spatial reflection $(x,y,z)\mapsto(-x,-y,-z)$, keeping the same coordinate-oriented tetrad and future time axis in the two experiments. The two electric blocks coincide and the magnetic blocks have opposite sign (the mixed block has three spatial indices). These are legal vacuum geometries with the same preparation rule for Fermi positions. In each take the actual velocities just specified using its own $B$. These are bounded perturbations of the transported rest velocity, with $u_i=(a_i\times Ba_i)/6+O(h)$; $|k|$ can be made arbitrarily small for a prescribed positive bias bound. The reduced data agree through order $h^3$ although $B$ differs. The even raw triangle data are not constrained to agree. This is a local exact-vacuum comparison, not a statement about global energy or plane-wave detection sensitivity.
\end{proof}

\section{Relation to previous measurements and limitations}
The standard gravitational compass uses relative acceleration \cite{compass}. The clock compass of Puetzfeld, Obukhov and L\"ammerzahl \cite{clock} derives a relative clock-rate expression and explicitly solves for vacuum curvature with specified comparison-clock configurations (their vacuum solution (99)--(113) and Fig.~6 in the arXiv version). The extended compass \cite{extended} continues this clock-rate approach and studies kinematic parameters and inference. Neither the existence of a curvature inverse nor eliminating frame parameters from appropriate data is a new principle here. Our comparison is a different set of data: completed null returns with only the central clock, with a shared set of unknown independent initial relay velocities. It does not treat the comparison clocks as if they were passive relays.

Frauendiener's local Sagnac curvature flux \cite{frau,fraugw} includes the mixed curvature term of \eqref{mag}; for a limiting triangle the signed area vector is $C/2$ and the centroid is $(a+b)/3$, giving the same propagation difference $2C\cdot B(a+b)/3$. His assigned spatial curve and its reversal do not supply the additional symmetric relative-motion constraints of \eqref{sym}. The analysis of deformable interferometers by Ori and Avron \cite{ori} allows changing common optical paths in special relativity, so motion-induced asymmetry itself is also established. A recent far-zone Sagnac analysis by Javadinezhad and Seraj \cite{holonomy} finds vanishing leading phase shift for freely falling observers for a centred planar loop (their Sec.~5.3). That cancellation uses a centred spatial path and a radiation hierarchy, whereas the centre here is a triangle vertex and the observable is a pair of first-return times on released relays. It is not a no-go for the local inverse.

The treatment of moving optical endpoints and the elimination of motion or noise from spacecraft data have extensive precedents \cite{lisa,motion}. Time-delay interferometry without synchronization \cite{unsync} still combines local phase or frequency records from different spacecraft. The observable-based reformulation \cite{observable} constructs delay combinations from distributed onboard phasemeter and ranging measurements, including clock drift and instrument delays. Modulation-assisted interferometric ranging \cite{matdir} estimates inter-spacecraft light travel times from laser phase combinations. A 2026 hardware testbed \cite{testbed} likewise uses phasemeter-compatible outputs with simulated delays, Doppler shifts and clock sidebands. These are not the same observation space as a single elapsed-time clock with unclocked zero-delay relays. The present inverse neither improves those noise-suppression schemes nor derives a gravitational-wave response function for their instruments. The distinction is the concrete shared-trajectory finite local coefficient inverse and the obstruction when the even data are discarded. The comparison is focused; it does not establish exhaustive priority or exclude an equivalent result in other optical-compass formulations.

The trusted initial Fermi positions in \eqref{positions} are essential: a radial placement error $O(h^3)$ contributes at the curvature order. No procedure for calibrating those positions, implementing initial simultaneity, or guaranteeing an $O(h^2)$ velocity bound using only the output clock is asserted. Unknown forwarding delays or recoil at the same order also change the model. The $O(h^4)$ timing remainder is for a fixed smooth metric on a local nondegenerate causal patch and bounded scaled velocities; uniformity over an entire class of metrics would require common derivative and neighborhood controls. Instrumental time error would be amplified by $h^{-3}$ before the fixed linear inverse; no noise optimization, exact finite-scale identification, finite wavelength treatment, global minimality, nonvacuum inversion or experimental realization is claimed.

\section*{Conclusion}
A joint record of radial and directed triangular first arrivals can remove bounded independent initial velocity errors in an explicit one-clock, five-relay vacuum curvature inverse. Retaining the even raw timings is essential to this construction: their symmetric motion constraints leave a common infinitesimal rotation, which the odd data then distinguish from the magnetic block. The vacuum negative control shows why reversal by itself is insufficient in the specified reduced-record class. The statement is limited to the cubic local coefficient model and its stipulated geometric preparation.

\section*{Declarations}
\noindent\textbf{Author contributions.} Lin Tao is the sole author and is responsible for the work.\\
\textbf{Funding.} No external funding was received.\\
\textbf{Conflicts of interest.} The author declares no conflicts of interest.\\
\textbf{Data availability.} All inputs appear below. The supplementary archive contains the exact rank check. No observational data were used.\\
\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\appendix
\section{Exact algebraic reproduction}
The following Python/SymPy code generates the rational matrices from the stated geometry, independently of the displayed numerical entries. The rows of $F$ below are equivalent to the 25 raw cubic rows by invertible linear data transformations: the ten echoes, seven symmetric constraints, and eight odd constraints (the last using \eqref{extra}). The determinant printed for $F$ is for this equivalent rational matrix, not the raw-time matrix. No numerical tolerance is used.
\begin{verbatim}
import sympy as s
q = s.Rational
p = [s.Matrix(a)/5 for a in [(5,0,0),(0,5,0),(3,4,0),
                              (3,0,4),(0,3,4)]]
P = [(0,1),(0,2),(0,3),(0,4),(1,3),(1,4),(2,3)]
K = P + [(1,2)]
e,b,v,o = [s.symbols(x) for x in ('e:5','b:5','v:15','o:3')]
def stf(x):
    a,d,c,f,g = x
    return s.Matrix([[a,c,f],[c,d,g],[f,g,-a-d]])
E,B = stf(e),stf(b)
V = [s.Matrix(v[3*i:3*i+3]) for i in range(5)]
echo = [2*(t+1)*a.dot(w)-((t+1)**2+q(1,3))*a.dot(E*a)
        for a,w in zip(p,V) for t in [0,1]]
even = [p[i].dot(V[j])+p[j].dot(V[i]) for i,j in P]
odd = [p[j].dot(V[i])-p[i].dot(V[j])
       +q(2,3)*p[i].cross(p[j]).dot(B*(p[i]+p[j]))
       for i,j in K]
F = s.Matrix(echo+even+odd).jacobian(e+b+v)
R = s.Matrix([a.dot(w) for a,w in zip(p,V)]+even).jacobian(v)
rot = s.Matrix.vstack(*[s.Matrix(o).cross(a) for a in p])
D = s.Matrix(odd).subs(dict(zip(v,list(rot)))).jacobian(o+b)
LE = s.Matrix([a.dot(E*a) for a in p]).jacobian(e)
ker = D[:-1,:].nullspace()[0]
assert LE.det() == q(13824,15625) and R.rank() == 12
assert F.rank() == 25 and F[:-1,:].rank() == 24
assert F.det() == q(17592186044416,20599365234375)
assert D.det() == q(4194304,732421875)
assert D[:-1,:].rank() == 7 and D[:-1,:3].rank() == 3
assert (D*ker)[-1] == -q(4,15)
print('Exact rank and kernel checks passed.')
\end{verbatim}

\begingroup\small\raggedright

\endgroup
\end{document}